\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}
\usepackage[margin=24mm,top=25mm,bottom=24mm,headheight=23pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,57,82}
\definecolor{accent}{RGB}{17,99,105}
\newcommand{\PaperColor}[1]{\color{#1}}
\usepackage{fancyhdr,titlesec}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  pdfauthor={Zhi-Hong Sun},
  pdftitle={Ramanujan-type supercongruences involving C(2k,k) C(3k,k) C(6k,3k)},
  pdfsubject={A uniform proof by factorial interpolation and modular correspondences},
  bookmarksnumbered=true]{hyperref}
\newcommand{\binomproduct}{\binom{2k}{k}\binom{3k}{k}\binom{6k}{3k}}
\renewcommand{\sectionmark}[1]{\markboth{#1}{}}

\fancypagestyle{first}{\fancyhead{}}
\titleformat{\section}{\PaperColor{ink}\large\bfseries}{\thesection}{0.7em}{}
\titleformat{\subsection}{\PaperColor{ink}\normalsize\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 2pt}{4pt}
\newtheoremstyle{result}{6pt}{6pt}{\normalfont}{}{\bfseries\PaperColor{ink}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem*{theorem}{Theorem}
\newtheorem*{lemma}{Matrix lemma}
\newtheorem*{corollary}{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\RR}{\mathcal R}
\newcommand{\LL}{\mathcal L}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\res}[1]{\langle #1\rangle}
\newcommand{\ii}{\mathrm i}
\newcommand{\trp}{\mathsf T}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\newcommand{\DD}{\partial}
\newcommand{\Frob}{\varphi}
\newcommand{\jet}{\mathcal J}
\newcommand{\subhead}[1]{\par\addvspace{6pt}\noindent{\bfseries\PaperColor{accent}#1}\enspace}
\numberwithin{equation}{section}
\newcommand{\compactdisplays}{%
  \setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}%
  \setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{2pt}%
  \setlength{\belowdisplayshortskip}{3pt}}
\title{Ramanujan-type supercongruences\\[3pt]involving \(\binomproduct\)}
\author{Zhi-Hong Sun}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{first}
  \begin{center}
    {\LARGE\bfseries\PaperColor{ink}\@title\par}
  \end{center}
  \centerline{\@author}}
\makeatother
\renewenvironment{abstract}
  {\begin{quotation}\small\noindent\textbf{\PaperColor{accent}\abstractname.}}
  {\end{quotation}}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}

\maketitle
\begin{abstract}
We prove six Ramanujan-type supercongruences modulo \(p^3\) by
three-point interpolation and cyclic isogenies. At discriminant \(-16\), the generators \(2\ii\) and
\(1+2\ii\) of the same order have norms four and five. The latter gives
three distinct eigenvalues and a uniform proof for split and inert
primes. For the degree-four transformation we recover the sign even
when two eigenvalues coincide. Outside a finite set of primes, the
same argument relates truncations of lengths \(pn\) and \(n\) for
every positive integer \(n\).
\end{abstract}
\par\smallskip
 \par  {\bf Keywords}: Supercongruences, binomial coefficients,
three-point interpolation, Frobenius matrices,
complex multiplication, hypergeometric series
 \par{\bf Mathematics Subject Classification}: Primary 11A07, Secondary 11B65, 11C08, 11C20

\section{Introduction and main result}\label{sec:intro}
Write \(\leg{a}\) for the Legendre symbol, reducing rational \(p\)-adic
units modulo \(p\). Put
\[
 g_k=\binom{2k}{k}\binom{3k}{k}\binom{6k}{3k}
     =\frac{(6k)!}{(3k)!(k!)^3},\qquad
 H_p(x)=\sum_{k=0}^{p-1}g_kx^k,\qquad \theta=x\frac{d}{dx}.
\]

\begin{theorem}
Each congruence holds for every prime \(p>3\) not dividing its denominator.
\begin{align}
 \sum_{k=0}^{p-1}(63k+5)\frac{g_k}{66^{3k}}
 &\equiv5p\leg{-33}\pmod{p^3}, \label{eq:d16}\\
 \sum_{k=0}^{p-1}(342k+25)\frac{g_k}{(-96)^{3k}}
 &\equiv25p\leg{-6}\pmod{p^3}, \label{eq:d19}\\
 \sum_{k=0}^{p-1}(506k+31)\frac{g_k}{(-12288000)^k}
 &\equiv31p\leg{-30}\pmod{p^3}, \label{eq:d27}\\
 \sum_{k=0}^{p-1}(5418k+263)\frac{g_k}{(-960)^{3k}}
 &\equiv263p\leg{-15}\pmod{p^3}, \label{eq:d43}\\
 \sum_{k=0}^{p-1}(261702k+10177)\frac{g_k}{(-5280)^{3k}}
 &\equiv10177p\leg{-330}\pmod{p^3}, \label{eq:d67}\\
 \sum_{k=0}^{p-1}(545140134k+13591409)\frac{g_k}{(-640320)^{3k}}
 &\equiv13591409p\leg{-10005}\pmod{p^3}. \label{eq:d163}
\end{align}
\end{theorem}

\subhead{The common parameter.}
Index the six sums by \(d=16,19,27,43,67,163\), respectively.
Write \(A_dk+B_d\) for the weight and \(j_d^k\) for the signed
denominator. Thus \eqref{eq:d16} includes \(p=5,7\) as well as all
\(p>11\). Put \(w=1/j_d\). At each point of complex multiplication (CM)
of discriminant \(-d\) we use a cyclic isogeny with \(j\)-invariant \(j_d\)
at both ends. The respective degrees are \(5,5,7,11,17,41\). We prove
\[
 (B_d,A_d,0)F_w=p\leg{-d(1-1728w)}(B_d,A_d,0)
\]
away from finitely many primes. The first column gives the congruence.

\subhead{Background.}
The corresponding series for \(1/\pi\) are Nos.~10 and 3--7 in
Cohen and Guillera \cite[p.~7]{CG}. For \(p>5\), \eqref{eq:d16} and \eqref{eq:d27}
are the fourth and sixth congruences in Z.-H.~Sun's Conjecture~6.11
\cite{ZHD}. Zudilin \cite[(21)]{Zud} proposed \eqref{eq:d43}.
Equations \eqref{eq:d19}, \eqref{eq:d67} and \eqref{eq:d163} occur in
Z.-W.~Sun's Conjectures A9, A11 and A12 \cite{ZWS}.
Z.-H.~Sun \cite[Theorems~5.1--5.5 and 5.7]{ZHS} proved the split-prime
cases. Here the action of Frobenius on a pair of eigenvalues accounts
for both the split and the inert cases.

Pineda Montoya and Men\dj u\v{s}i\'c \cite[Theorem~28.1]{PMM} relate
truncations of lengths \(pn\) and \(n\) under transfer and crystalline
comparison hypotheses. For \(n=1\) we prove all six congruences
without these hypotheses. We also cover \(p=5\) in \eqref{eq:d16},
which lies outside the stated range of that theorem.
For primes satisfying the hypotheses of Section~\ref{sec:lift}, we
derive the corresponding congruence \eqref{eq:block} for every
\(n\ge1\) from the same matrix identity.

\section{A matrix for the truncated series}\label{sec:matrix}
Throughout, \(p\) is a prime with \(p\ge5\).
Put \(N=1728\), \(R(x)=1-Nx\), \(a(x)=864x/R(x)\), \(b(x)=60x/R(x)\), and
\[
 B(x)=\begin{pmatrix}
 -a(x)&2&0\\ b(x)&0&1\\0&2b(x)&a(x)
 \end{pmatrix},\qquad
 E(x)=\begin{pmatrix}
 1&0&0\\0&1/2&0\\-b(x)&-a(x)/2&1/2
 \end{pmatrix}.
\]
Use indices \(0,1,2\) and put \(Q(v)=v_0v_2-v_1^2\),
\(\Pi=\diag(1,p,p^2)\), \(D=t\,d/dt\) and \(\ell_u=Du/u\).

Let \(\RR\) be a \(p\)-adically complete \(\Z_p\)-algebra embedded in
\(\Z_p[[t]]\), stable under \(D\), with an evaluation map at a point \(P\)
into the integers of a finite unramified extension of \(\Q_p\).
A value at zero means the constant term at the chosen cusp.
We construct this ring in Section~\ref{sec:lift}.

\begin{lemma}
Let \(w, R(w)\in\Z_p^\times\) and \(f=t^r u,\ g=t^{pr}v\) with \(r\ge1\), \(u,v\in\RR^\times\) and
\(u(0)=v(0)=1\). Suppose \(1-Nf,1-Ng\) are units in \(\RR\) and
\[
 \lambda=f^p/g\in1+p\RR,\qquad f(P)=g(P)=w.
\]
There exists \(U=U_{f,g}\in M_3(\RR)\) satisfying
\begin{equation}
 DU=\ell_f B(f)U-\ell_g U B(g),\qquad U(0)=\Pi. \label{eq:connection}
\end{equation}
The matrix \(L=U(P)\) depends only on \(p,w\) and satisfies
\begin{equation}
 \det L=p^3,\qquad Q(Lv)=p^2Q(v). \label{eq:form}
\end{equation}
With \(\chi=\leg{1-Nw}\) and \(F_w=\chi E(w)^{-1}LE(w)\), one has
\begin{equation}
 (F_w)_{i0}\equiv(\theta^i H_p)(w)\pmod{p^3}\qquad (i=0,1,2). \label{eq:column}
\end{equation}
\end{lemma}

\noindent
We prove the lemma in Sections~\ref{sec:matrix}--\ref{sec:norm}.
We use the factorial blocks of Pineda Montoya \cite[Section~2]{PM}.
The reduction of weights and the matrix differential equation below
correspond to \cite[Proposition~4.1 and equation~(6.2)]{PM}.
Here the factor \((f^p/g)^X\) allows us to replace \(f^p\) by \(g\)
in the second argument of the matrix. This freedom lets us choose a
Frobenius lift fixing the common value \(w\) in Section~\ref{sec:lift}.

\subsection*{Finite differences of the factorial blocks}
For any \(p\)-adically complete ring \(S\), denote by \(S\res{X}\) the ring
of power series over \(S\) whose coefficients tend to zero \(p\)-adically.
With \(\Delta f(X)=f(X+1)-f(X)\), let
\[
 b_0(X)=\prod_{j=1}^{p-1}(1+pX/j)-1,\qquad
 G(n)=\frac{(pn)!}{p^n n!\,((p-1)!)^n}=\prod_{i=0}^{n-1}(1+b_0(i)).
\]
We have \(\sum_{j=1}^{p-1} j^{-2}\equiv0\pmod p\) by inversion in
\(\mathbb F_p^\times\). Pairing \(j\) with \(p-j\) gives
\(2\sum j^{-1}\equiv-p\sum j^{-2}\equiv0\pmod{p^2}\). The linear and
quadratic coefficients of \(b_0\) therefore lie in \(p^3\Z_p\), and its
degree-\(j\) coefficient lies in \(p^j\Z_p\). Hence
\(v_p(\Delta^j b_0(n))\ge\max(3,j)\).

Set \(u_r=\Delta^rG(0)\). Applying the finite difference product rule to
\(\Delta G=b_0G\) gives
\[
 u_{r+1}=\sum_{j=0}^r\binom rj(\Delta^j b_0)(r-j)u_{r-j}.
\]
Since \(u_0=1\) and \(\max(3,j)\ge 3(j+1)/4\), induction gives
\(v_p(u_r)\ge\max(3,3r/4)\) for \(r\ge1\). For \(r<p\), \(r!\) is a unit.
For \(r\ge p\), \(v_p(r!)\le r/(p-1)\le r/4\), so
\(v_p(u_r/r!)\ge\lceil r/2\rceil\ge3\), even for \(p=5\).
The Newton series
\[
 G(X)=\sum_{r\ge0}u_r\binom Xr\in1+p^3\Z_p\res{X}
\]
converges and agrees with \(G(n)\) for \(n\ge0\) by expanding \((1+\Delta)^n\).

\begingroup\compactdisplays
\section{From factorial blocks to three rows}\label{sec:reduction}
As the restricted series \(G(X+1)-(1+b_0(X))G(X)\) vanishes at all
\(p^j\to0\), it is zero by consideration of the lowest nonzero term.
Pairing \(j\) with \(p-j\) gives \(b_0(-1-X)=b_0(X)\), so \(G(X)G(-X)\)
is 1-periodic and identically \(1\). Put
\begin{equation}
 \Phi(X)=\frac{G(6X)}{G(3X)G(X)^3},\qquad
 \Phi(n)=\frac{g_{pn}}{g_n},\qquad
 \Phi(X)-1\in p^3X^3\Z_p\res{X}. \label{eq:phi}
\end{equation}
The middle equality follows by cancelling factorials. For the last assertion,
\(\Phi\equiv1\pmod{p^3}\), \(\Phi'(0)=(6-3-3)G'(0)=0\), and comparison
of quadratic coefficients in \(\Phi(X)\Phi(-X)=1\) finishes the proof.

\subsection*{The recurrence and its differential equation}
Set
\[
 H(X)=(X+1/2)(X+1/6)(X+5/6),\qquad
 A_r(X)=\prod_{j=0}^{r-1}\frac{NH(X+j)}{(X+j+1)^3}.
\]
Thus \(A_r(0)=g_r\), and the full block of length \(p\) satisfies
\begin{equation}
 (X+1)^3 A_p(pX)\Phi(X)=NH(X)\Phi(X+1). \label{eq:rec}
\end{equation}
The factor \((X+1)^3\) cancels the possible pole at \(X=-1\), so both
sides are restricted series over \(\Q_p\). For \(X=n\ge0\) both equal
\((n+1)^3 g_{p(n+1)}/g_n\), which proves \eqref{eq:rec}.

For the formal series \(Y=\sum_{n\ge0}g_nx^n\) the recurrence
\(n^3g_n=NH(n-1)g_{n-1}\) reads \(\theta^3Y=NxH(\theta)Y\).
Thus \(\jet Y=(Y,\theta Y,\theta^2Y)^{\trp}\) satisfies
\[
 \theta\jet Y=A(x)\jet Y,\qquad
 A(x)=\begin{pmatrix}
 0&1&0\\0&0&1\\
 120x/R(x)&1104x/R(x)&2592x/R(x)
 \end{pmatrix}.
\]
To each monomial associate a row vector by the recursion
\begin{equation}
 \LL_x(1)=(1,0,0),\qquad
 \LL_x(X^{j+1})=\theta\LL_x(X^j)+\LL_x(X^j)A(x).
 \label{eq:rows}
\end{equation}
The rows lie in \(\Z_p[x,R(x)^{-1}]^3\). Substituting \(x=g(t)\)
after differentiation and using \(R(g)\in\RR^\times\) gives a continuous
\(\RR\)-linear map \(\LL_g:\RR\res{X}\to\RR^3\).

The images of \(1,X,X^2\) are the three standard rows. The last row of
\(A(x)\) gives \(\LL_x(X^3)=Nx\LL_x(H)\). Apply the operator
\(v\mapsto\theta v+vA(x)\) repeatedly to this identity. As \(\theta(xv)=x(\theta+1)v\), this gives
\(\LL_x(X^{j+3})=Nx\LL_x(H(X)(X+1)^j)\) for \(j\ge0\).
By linearity and continuity, for \(q\in\RR\res{X}\),
\begin{equation}
 \LL_g\bigl(X^3 q(X)-NgH(X)q(X+1)\bigr)=0. \label{eq:kernel}
\end{equation}
The chain rule in \eqref{eq:rows} gives a second identity,
\begin{equation}
 D\LL_g(C)=\LL_g(DC)+\ell_g\bigl(\LL_g(XC)-\LL_g(C)A(g)\bigr).
 \label{eq:chain}
\end{equation}
Here \(D\) acts on coefficients in \(\RR\). Both \(D\) and the shift
\(X\mapsto X+1\) are \(p\)-adically continuous.

\subsection*{The interpolated block}
Put \(q(X)=\Phi(X)\lambda^X\), where
\(\lambda^X=\exp(X\log\lambda)\), and define
\[
 C_i(X)=q(X)\sum_{r=0}^{p-1}(pX+r)^i A_r(pX)f^r
 \qquad (0\le i\le3).
\]
These series belong to \(\RR\res{X}\) since \(r<p\).
Let row \(i\) of \(F\) be \(\LL_g(C_i)\) for \(i=0,1,2\).
The relation \(D\log\lambda=p\ell_f-\ell_g\) gives
\(DC_i=\ell_f C_{i+1}-\ell_g XC_i\) for \(0\le i\le2\).
Here \(\Phi(n)A_r(pn)=g_{pn+r}/g_n\) for every integer \(n\ge0\).

\section{Three-point interpolation and normalization}\label{sec:norm}
\sectionmark{Three-point interpolation}
To eliminate \(C_3\), use
\((pX+r)^3A_r(pX)=NH(pX+r-1)A_{r-1}(pX)\)
for \(r\ge1\). Shifting the index by one cancels all interior terms, leaving
\begin{align*}
 &C_3-Nf\bigl(C_3+\tfrac32 C_2+\tfrac{23}{36}C_1+\tfrac5{72}C_0\bigr)\\
 &\qquad=q(X)\bigl((pX)^3-f^p(pX+p)^3 A_p(pX)\bigr)\\
 &\qquad=p^3\bigl(X^3q(X)-NgH(X)q(X+1)\bigr),
\end{align*}
where the last step uses \eqref{eq:rec} and \(f^p=g\lambda\).
Here the terms at the two endpoints correspond to \(r=0\) and \(r=p\).
By \eqref{eq:kernel} the difference vanishes under \(\LL_g\), so
\(\LL_g(C_3)\) is the last row of \(A(f)F\).
Substituting \(DC_i=\ell_f C_{i+1}-\ell_g XC_i\) in \eqref{eq:chain} gives
\(D\LL_g(C_i)=\ell_f\LL_g(C_{i+1})-\ell_g\LL_g(C_i)A(g)\), whence
\begin{equation}
 DF=\ell_f A(f)F-\ell_g F A(g),\qquad F(0)=\Pi. \label{eq:F}
\end{equation}
Indeed \(f(0)=g(0)=0\), \(\lambda(0)=1\), and \(\LL_0\) keeps just the
first three coefficients of a series, so the initial value follows from
\eqref{eq:phi}.

\subsection*{Recovering the columns}
For \(r<p\), the coefficient of \(X^j\) in \((pX+r)^i A_r(pX)\) belongs to
\(p^j\Z_p\). The corresponding coefficient of \(\lambda^X\) belongs to
\(p^{j-v_p(j!)}\RR\). The bound \(v_p(j!)\le j/(p-1)\) gives
\(j-v_p(j!)\ge\min(j,3)\). Since
\(\min(j,3)+\min(k,3)\ge\min(j+k,3)\), the same bound holds for products.
By \eqref{eq:phi}, each \(C_i\) has degree at most two modulo \(p^3\).
Since \(\LL_g\) sends \(1,X,X^2\) to the standard rows, row \(i\) of
\(F\) is congruent modulo \(p^3\) to the first three coefficients of
\(C_i\), in increasing order. In particular,
\begin{equation}
 F_{i0}\equiv C_i(0)=\sum_{r=0}^{p-1}r^i g_r f^r
            \pmod{p^3}\qquad (i=0,1,2). \label{eq:prec}
\end{equation}
The same coefficient bounds put the second and third columns in
\(p\RR^3\) and \(p^2\RR^3\), respectively.

To recover all three columns from values, put \(V_j=(C_i(j))_{i=0}^2\)
for \(j=0,1,2\). Lagrange interpolation gives
\[
 F\equiv
 \left(V_0,\ \frac{-3V_0+4V_1-V_2}{2},\
                \frac{V_0-2V_1+V_2}{2}\right)\pmod{p^3}.
\]
Evaluating the integral series \(C_i\) directly avoids division by
\(g_1\) or \(g_2\) modulo \(p^3\).

\subsection*{The square root}
Direct matrix multiplication gives
\((\theta E+EA)E^{-1}=B+aI\). Define
\[
 \delta=(1-Nf)^{(p-1)/2}
 \left(\frac{1-Ng}{(1-Nf)^p}\right)^{1/2},\qquad
 U=\delta^{-1}E(f)F E(g)^{-1}.
\]

Since \(g\equiv f^p\pmod p\), the ratio under the square root is \(1\)
modulo \(p\). Choose the root in \(1+p\RR\). Then
\[
 \delta^2=\frac{1-Ng}{1-Nf},\qquad
 \delta(0)=1,\qquad
 \frac{D\delta}{\delta}=\ell_f a(f)-\ell_g a(g).
\]
Substituting these relations into \eqref{eq:F} proves
\eqref{eq:connection}, since \(E(0)=\diag(1,1/2,1/2)\) commutes with \(\Pi\).
At \(P\) we have \(\delta(P)^2=1\) and
\(\delta(P)\equiv(1-Nw)^{(p-1)/2}\pmod p\).
Euler's criterion therefore gives \(\delta(P)=\chi\).

The rows defining \(\LL_g\) are differentiated in \(x\) before the
substitution \(x=g\). Thus evaluation of \(F\) uses only
\(f(P)=g(P)=w\) and \(\lambda(P)=w^{p-1}\). Hence
\(L=U(P)\) depends only on \(p,w\). Since \(\chi^2=1\), \(F(P)=\chi E(w)^{-1}LE(w)=F_w\).
Now \eqref{eq:prec} gives \eqref{eq:column}.
\endgroup

\subsection*{Uniqueness and the quadratic form}
We record a uniqueness argument that we shall also use for the modular
correspondence. Suppose \(DY=A_0(t)Y-YC_0(t)\) over \(\Q_p[[t]]\), with
\(A_0(0)\) and \(C_0(0)\) nilpotent. If two solutions with the same
constant term differed first in degree \(n>0\), their difference there
would satisfy
\[
 nY_n=A_0(0)Y_n-Y_nC_0(0).
\]
The operator on the right is nilpotent, being the difference of commuting
nilpotent operators. It cannot have eigenvalue \(n\).

By \eqref{eq:connection}, \(\tr B=0\) gives \(\det U=\det\Pi=p^3\).
For the matrix \(\mathcal G\) of \(Q\), we have
\[
 \mathcal G=\begin{pmatrix}0&0&1/2\\0&-1&0\\1/2&0&0\end{pmatrix},
 \qquad B(x)^{\trp}\mathcal G+\mathcal G B(x)=0.
\]
Consequently \(W=U^{\trp}\mathcal G U\) satisfies
\[
 DW=-\ell_g\bigl(B(g)^{\trp}W+WB(g)\bigr),\qquad W(0)=p^2\mathcal G.
\]
The constant matrix \(p^2\mathcal G\) is a solution with the same initial value.
Since \(B(0)\) is nilpotent, uniqueness gives \(W=p^2\mathcal G\).
Specializing at \(P\) proves \eqref{eq:form} and completes the proof of
the matrix lemma.\hfill\(\square\)

\section{An eigenvector criterion}\label{sec:criterion}
The following observation separates the linear algebra from the
calculation of the CM values. For \(K\ne0\) set
\[
 \mathcal M(K,h)=\frac1K
 \begin{pmatrix}1&0&0\\h&K&0\\h^2&2hK&K^2\end{pmatrix},
 \qquad S(c)=\mathcal M(1,c).
\]
Let \(\sigma\) be arithmetic Frobenius in a finite unramified extension of
\(\Q_p\). Suppose \(\kappa\ne0,\pm1\), \(c\in\Q\), and
\begin{equation}
 M_*=\mathcal M(\kappa,c(\kappa-1)),\qquad
 M_*L=L\,\sigma(M_*),\qquad
 \sigma(\kappa)=\kappa^\varepsilon,\quad\varepsilon\in\{1,-1\}.
 \label{eq:crit}
\end{equation}
For integers \(A_*,B_*\) with \(2cA_*=B_*\), we claim that
\begin{equation}
 (B_*,A_*,0)F_w=\chi\varepsilon p\,(B_*,A_*,0).
 \label{eq:row}
\end{equation}

\begin{proof}
Write \(S=S(c)\), \(J=SLS^{-1}\). Direct multiplication gives
\(SM_*S^{-1}=\diag(\kappa^{-1},1,\kappa)\). Since \(\sigma(S)=S\),
\eqref{eq:crit} yields
\[
 \diag(\kappa^{-1},1,\kappa)J
 =J\diag(\kappa^{-\varepsilon},1,\kappa^\varepsilon).
\]
The three eigenvalues are distinct in characteristic zero, even if
some of them coincide after reduction modulo \(p\). Comparing entries
over the coefficient field shows that \(J\) is diagonal for
\(\varepsilon=1\) and anti-diagonal for \(\varepsilon=-1\).

Let \(\mu\) be the middle entry of \(J\), and \(u,v\) its two other
nonzero entries. Since \(S\) preserves \(Q\), \eqref{eq:form} holds for
\(J\) as well. Comparing the product of the first and last coordinates
gives \(uv=p^2\), and the determinant gives \(p^3=\varepsilon uv\mu\).
Thus \(\mu=\varepsilon p\). The middle row of \(SE(w)\) is
\((c,1/2,0)\). The identity \(F_w=\chi E(w)^{-1}LE(w)\) now gives
\((2c,1,0)F_w=\chi\varepsilon p(2c,1,0)\). Multiplication by \(A_*\)
proves \eqref{eq:row} in characteristic zero.
\end{proof}

Taking the first column in \eqref{eq:row} and using \eqref{eq:column} gives
\begin{equation}
 \sum_{k=0}^{p-1}(A_* k+B_*)g_kw^k
 \equiv B_*p\,\chi\varepsilon\pmod{p^3}.
 \label{eq:master}
\end{equation}
This order of operations requires no division by \(A_*\) modulo \(p\).

\section{Modular correspondences and the weights}\label{sec:transform}
\sectionmark{Modular correspondences}
For each \(d\) put \(r_d=\gcd(2,d)\) and \(m=(r_d^2+d)/4\).
All these \(m\) are prime. A noncuspidal point of \(X_0(m)\)
represents a cyclic isogeny of degree \(m\) with reciprocal
\(j\)-invariants
\[
 x_1(z)=\frac1{j(z)},\qquad x_2(z)=\frac1{j(mz)}.
\]
Use \(t=x_1\) locally. Put \(l_j=\ell_{x_j}\), \(a_j=a(x_j)\),
\(b_j=b(x_j)\), and define
\begin{equation}
 K=\frac{l_1}{l_2},\qquad
 h=\frac{l_2a_2-l_1a_1-DK/K}{2l_2},\qquad M=\mathcal M(K,h).
 \label{eq:defM}
\end{equation}
Both \(K\) and \(h\) are unchanged if we multiply \(D\) by a common
nonzero function and recompute the \(l_j\). In particular, we can check
the rational differential identity
\begin{equation}
 DM=l_2 B(x_2)M-l_1 M B(x_1) \label{eq:pullback}
\end{equation}
on the upper half-plane using \(\DD=(2\pi\ii)^{-1}d/dz\) in place of \(D\).

\subsection*{Verification from Ramanujan's identities}
Write \(E_2,E_4,E_6\) for the normalized Eisenstein series. For
\(x=1/j(z)\), set \(r=E_6/E_4\) and \(\alpha=(E_2/r-1)/12\).
The identities
\[
 \DD E_2=\frac{E_2^2-E_4}{12},\qquad
 \DD E_4=\frac{E_2E_4-E_6}{3},\qquad
 \DD E_6=\frac{E_2E_6-E_4^2}{2}
\]
and \(1-Nx=E_6^2/E_4^3\) give
\[
 \frac{\DD x}{x}=r,\qquad
 \frac{\DD r}{r}=r(2\alpha-a(x)),\qquad
 \DD\alpha=r\bigl(b(x)+a(x)\alpha-\alpha^2\bigr).
\]
In the coordinate \(z\), write \(l_1=r(z)\), \(l_2=mr(mz)\),
\(\alpha_1=\alpha(z)\), and \(\alpha_2=\alpha(mz)\).
Subtracting the logarithmic derivatives of \(l_1\) and \(l_2\) in
\eqref{eq:defM} gives
\begin{equation}
 h=\alpha_2-K\alpha_1
 =\frac{mE_2(mz)-E_2(z)+l_1-l_2}{12l_2}. \label{eq:h}
\end{equation}
Differentiating \(h=\alpha_2-K\alpha_1\) and using the preceding
identities yields
\[
 \DD K/K=l_2a_2-l_1a_1-2l_2h,\qquad
 \DD h=l_2(b_2+a_2 h-h^2)-l_1 K b_1.
\]
These two identities and \(l_1=K l_2\) give \eqref{eq:pullback} by matrix
multiplication. Because \eqref{eq:defM} uses only rational functions and
their derivatives with respect to \(t=x_1\), the identity holds over
\(\Q\) and hence over \(\Q_p\).

\subsection*{The CM point}
Take \(\tau=(r_d+\sqrt{-d})/2\) in the upper half-plane and put
\(z_0=\tau/m\). Then \(\tau^2-r_d\tau+m=0\), so
\[
 mz_0=r_d-\frac1{z_0}=\gamma z_0,\qquad
 \gamma=\begin{pmatrix}r_d&-1\\1&0\end{pmatrix}\in\mathrm{SL}_2(\Z).
\]
Thus \(j(z_0)=j(mz_0)=j(\tau)=j_d\) by \cite[Table 10.1]{Milla}.
For \(d=16\) we use \(j(1+2\ii)=j(2\ii)=66^3\). The point \(P\)
represented by \(z_0\) is algebraic since the map to the \(j\)-line is
finite. We have \(x_1(P)=x_2(P)=w\).

The ratio \(r=E_6/E_4\) has weight two. As \(mz_0=\gamma z_0\), we have
\[
 \kappa=K(P)=\frac{1}{mz_0^2}=\frac{\bar\tau}{\tau}
            =\frac{r_d^2-2m-r_d\sqrt{-d}}{2m},\qquad
 \bar\kappa=\kappa^{-1}.
\]

\subsection*{The ratio of the two coefficients}
Write \(E_2^*(z)=E_2(z)-3/(\pi\operatorname{Im}z)\) and
\(s_2=E_2^*E_4/E_6\). The correction terms cancel in \(mE_2(mz)-E_2(z)\).
Since \(E_2^*\) transforms with weight two,
\[
 mE_2(mz_0)-E_2(z_0)=(mz_0^2-1)E_2^*(z_0).
\]
At \(z_0\), in the analytic coordinate of \eqref{eq:h}, we also have
\(l_2=mz_0^2l_1\). Using the invariance of \(s_2\) gives
\begin{equation}
 c=\frac{h(P)}{\kappa-1}
 =\frac1{12}\left(1+\frac{(mz_0^2-1)E_2^*(z_0)}{l_1-l_2}\right)
 =\frac{1-s_2(\tau)}{12}. \label{eq:weight}
\end{equation}
The exact special values in \cite[Proposition 10.11 and Table 10.2]{Milla}
give \(2c=(1-s_2(\tau))/6=B_d/A_d\) in all six cases.
\begin{center}
\renewcommand{\arraystretch}{1.10}
\begin{tabular*}{0.97\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
 \(d\)& \(m\)& \(j_d\)& \(s_2(\tau)\)& \(A_d\)& \(B_d\)\\
\midrule
 \(16\)& \(5\)& \(66^3\)& \(11/21\)& \(63\)& \(5\)\\
 \(19\)& \(5\)& \(-96^3\)& \(32/57\)& \(342\)& \(25\)\\
 \(27\)& \(7\)& \(-12288000\)& \(160/253\)& \(506\)& \(31\)\\
 \(43\)& \(11\)& \(-960^3\)& \(640/903\)& \(5418\)& \(263\)\\
 \(67\)& \(17\)& \(-5280^3\)& \(33440/43617\)& \(261702\)& \(10177\)\\
 \(163\)& \(41\)& \(-640320^3\)& \(77265280/90856689\)& \(545140134\)& \(13591409\)\\
\bottomrule
\end{tabular*}
\end{center}
For \(d=16\), periodicity gives \(s_2(1+2\ii)=s_2(2\ii)\).
The choice \(1+2\ii\) gives \(\kappa=(-3-4\ii)/5\) at level five.
The choice \(2\ii\) gives \(\kappa=-1\) at level four
(Section~\ref{sec:quartic}).

\section{A Frobenius lift at the common value}\label{sec:lift}
Assume for now that \(p>3\), \(p\nmid j_d d m\), and \(R(w)\in\Z_p^\times\).
Section~\ref{sec:finish} treats the remaining primes.

\subsection*{The cusp and the point of complex multiplication}
Since \(p\nmid m\), the modular curve \(X_0(m)\) has a smooth proper
model over \(\Z_p\) with geometrically integral special fibre
\cite[Sections~7.2 and 7.3]{Parson}. The forgetful map to the
\(j\)-line is proper with finite geometric fibres. Indeed, away from
the cusps a fibre is given by the cyclic subgroups of order \(m\) of
an elliptic curve, up to automorphisms, and only the cusps lie over
\(j=\infty\). Thus the map is finite. The second projection is finite
as well, by the involution taking an isogeny to its dual.

Fix a place above \(p\) and let \(\bar P\) be the reduction of \(P\).
Both projections are \'etale at \(\bar P\). The common \(j\)-value
reduces to neither \(0\) nor \(1728\), so the only automorphisms are
\(\pm1\), which preserve every subgroup. Since the \(m\)-torsion is
\'etale, each cyclic subgroup lifts uniquely across a nilpotent
thickening of the elliptic curve. This proves the assertion for the
forgetful map, and duality gives the other case. Since \(t(P)=w\in\Z_p\),
the unique lift of \(\bar P\) over \(t=w\) is defined over an unramified
extension. This lift is \(P\).

At the cusp \(\infty\), \(t=x_1=q+O(q^2)\) and \(x_2=q^m+O(q^{2m})\)
with \(q=e^{2\pi\ii z}\). The two cusps are disjoint \'etale sections.
The zero divisors of \(x_1,x_2\) have no vertical component since the
projections are finite. Thus their multiplicities at \(\infty\) are
\(1,m\) on the integral model as well. It follows that \(t\) is \'etale at
the cusp and \(x_2=t^m u\) there with \(u(0)=1\).

Let \(\mathcal A\) be the semilocal ring at the closed points
\(\bar\infty,\bar P\), and let \(\RR\) be its \(p\)-adic completion.
Expansion at \(\infty\) gives an injection \(\RR\hookrightarrow\Z_p[[t]]\).
Indeed, modulo \(p\) the map factors through the local ring of the
integral special fibre at the cusp and then its completion. Both maps
are injective. An element with zero expansion thus belongs to \(p\RR\).
Dividing by \(p\) and repeating puts it in \(\bigcap_{n\ge1}p^n\RR=0\).
Evaluation at \(P\) extends to \(\RR\) by \(p\)-adic continuity.

The derivation \(D\) extends by \'etaleness. The element \(u=x_2/t^m\)
is a unit at both points. Here \(l_1=1\), and \(l_2=m+Du/u\) has
value \(m\) at the cusp. At \(\bar P\) both \(dx_2/dt\) and \(t/x_2\) are
units. Thus \(l_2\in\RR^\times\), \(M\in M_3(\RR)\), and \(M(0)=\diag(m,1,1/m)\).

\subsection*{Lifting the map on the base}
Define \(T=t^p(1+(w^{1-p}-1)t/w)\). Then \(T(w)=w\) and
\(T/t^p\in1+p\RR\). Since \(t\) is \'etale at both closed points,
\(\mathcal A\) is formally \'etale over \(\Z_p[t]\).
Regard each \(\RR/p^n\RR\) as a \(\Z_p[t]\)-algebra via \(t\mapsto T\).
Modulo \(p\) the map \(v\mapsto v^p\) respects this structure.
The kernel of \(\RR/p^{n+1}\RR\to\RR/p^n\RR\) has square zero for
\(n\ge1\), so formal \'etaleness lifts the map from \(\mathcal A\)
uniquely at each step. Passing to the inverse limit and completing
gives a \(\Z_p\)-algebra endomorphism \(\Frob\) of \(\RR\) with
\(\Frob(t)=T\) lifting absolute Frobenius.

Let \(\sigma\) be arithmetic Frobenius on the unramified coefficient
field of \(P\). For \(v\in\RR\) we have
\begin{equation}
 (\Frob v)(0)=v(0),\qquad (\Frob v)(P)=\sigma(v(P)),\qquad
 D(\Frob v)=\ell_T\Frob(Dv). \label{eq:lift}
\end{equation}
Write \(e_P\) for evaluation at \(P\). The maps \(e_P\circ\Frob\)
and \(\sigma\circ e_P\) agree modulo \(p\), where both send \(v\) to
\(v(P)^p\). They send \(t\) to the same element since \(T(w)=w=\sigma(w)\).
The uniqueness of the lifts just used, now with values in the integer
ring of the coefficient field modulo successive powers of \(p\), gives
the second identity. The same argument at the cusp uses \(T(0)=0\)
and the residue field \(\mathbb F_p\). For the last identity, both
sides are derivations relative to \(\Frob\) and take \(t\) to \(DT\).
Their difference vanishes on \(\mathcal A\) because
\(\Omega_{\mathcal A/\Z_p[t]}=0\), hence on \(\RR\) by continuity.

\subsection*{Compatibility with the correspondence}
Apply the matrix lemma to \(f_j=x_j\), \(g_j=\Frob x_j\), \(j=1,2\).
For \(f_j=t^r u\) the ratio \(f_j^p/g_j\) is
\((t^p/T)^r u^p/\Frob(u)\in1+p\RR\). The units \(R(x_j)\) have values \(1\) and
\(R(w)\) at the two points, so \(R(g_j)=\Frob(R(x_j))\) is a unit too.
By \eqref{eq:lift}, \(g_j(P)=\sigma(w)=w\). The matrices \(U_j\) have the
same value \(L\) at \(P\). We claim
\begin{equation}
 M U_1=U_2\Frob(M). \label{eq:compat}
\end{equation}
Indeed \(\ell_{g_j}=\ell_T\Frob(l_j)\) by \eqref{eq:lift}. Applying
\(\Frob\) to \eqref{eq:pullback} and multiplying by \(\ell_T\) gives
\[
 D(\Frob M)=\ell_{g_2} B(g_2)\Frob(M)
             -\ell_{g_1}\Frob(M)B(g_1).
\]
Differentiating the two sides of \eqref{eq:compat} using
\eqref{eq:connection} and \eqref{eq:pullback}, we find that each solves
\[
 DY=l_2 B(x_2)Y-\ell_{g_1}Y B(g_1).
\]
Their initial values agree since \((\Frob M)(0)=M(0)\) and
\(M(0)\) commutes with \(\Pi\). The two constant coefficient
matrices in the differential equation are multiples of the nilpotent
matrix \(B(0)\). Uniqueness in Section~\ref{sec:norm} therefore proves
\eqref{eq:compat} in \(\Q_p[[t]]\). Injectivity of the cusp expansion
gives the same identity in \(\RR\), where we can evaluate it at \(P\).
By \eqref{eq:lift} this gives
\[
 M(P)L=L\,\sigma(M(P)).
\]
By \eqref{eq:weight}, \(M(P)=\mathcal M(\kappa,c(\kappa-1))\).
The explicit formula for \(\kappa\) shows that \(\kappa\ne0,\pm1\) and
that the coefficient field contains \(\sqrt{-d}\). Arithmetic Frobenius
acts on this square root by \(\varepsilon=\leg{-d}\), since
\((\sqrt{-d})^p\equiv\varepsilon\sqrt{-d}\pmod p\)
and the two roots remain distinct.
Thus \(\sigma(\kappa)=\kappa^\varepsilon\), verifying \eqref{eq:crit}.

\section{The characters and the exceptional primes}\label{sec:finish}
\sectionmark{Characters and exceptional primes}
Applying \eqref{eq:master} with \(A_*=A_d,\ B_*=B_d\), we have proved
\begin{equation}
 \sum_{k=0}^{p-1}(A_dk+B_d)g_kw^k
 \equiv B_dp\leg{-dR(w)}\pmod{p^3}.
 \label{eq:common}
\end{equation}
Here \(\leg{R(w)}\) comes from the square root in Section~\ref{sec:norm}
and \(\leg{-d}\) records the action of Frobenius on the two outer
eigenvalues. The latter sign is \(+1\) for split primes and \(-1\) for
inert primes in \(\Q(\sqrt{-d})\).

For example, \(d=16\) gives \(R(w)=1323/1331=33(21/121)^2\).
Thus
\[
 \varepsilon=\leg{-1},\qquad \chi=\leg{33},\qquad
 \chi\varepsilon=\leg{-33}.
\]
For \(d=27\), \(R(w)=10(253/800)^2\) and \(\varepsilon=\leg{-3}\),
giving \(\chi\varepsilon=\leg{-30}\).

\subsection*{One square-class calculation}
Let \(\delta_d\) be the squarefree part of \(d\). With \(r_d=\gcd(2,d)\),
the table gives \(|j_d|=r_dD_d a_d^2\) and
\(|j_d-1728|=r_d\delta_d b_d^2\).
\begin{center}
\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrrrl@{}}
\toprule
 \(d\)& \(\delta_d\)& \(D_d\)& \(a_d\)& \(b_d\)& Exceptional primes\\
\midrule
 \(16\)& \(1\)& \(33\)& \(66\)& \(378\)& \(5,7\)\\
 \(19\)& \(19\)& \(6\)& \(384\)& \(216\)& \(5,19\)\\
 \(27\)& \(3\)& \(30\)& \(640\)& \(2024\)& \(7,11,23\)\\
 \(43\)& \(43\)& \(15\)& \(7680\)& \(4536\)& \(7,11,43\)\\
 \(67\)& \(67\)& \(330\)& \(21120\)& \(46872\)& \(7,17,31,67\)\\
 \(163\)& \(163\)& \(10005\)& \(5122560\)& \(40133016\)& \(7,11,19,41,127,163\)\\
\bottomrule
\end{tabular*}
\end{center}
Since \(d/\delta_d\) is a square and \(R(w)>0\), the character in
\eqref{eq:common} follows from
\[
 -\delta_d R(w)=-\delta_d\,\frac{j_d-1728}{j_d}
        =-D_d\left(\frac{\delta_d b_d}{D_d a_d}\right)^2.
\]
The last column lists the primes \(p>3\) dividing \(m\delta_d b_d\)
with \(p\nmid j_d\). These are exactly the extra exclusions in
Section~\ref{sec:lift}.

\subsection*{The finite verification}
For every excluded pair compute \(t_k=g_kw^k\) modulo \(p^3\) by
\[
 t_0=1,\qquad t_{k+1}=t_k\,\frac{24(2k+1)(6k+1)(6k+5)w}{(k+1)^3}
 \qquad(0\le k<p-1).
\]
All denominators are units. The last two columns give the least
nonnegative residues of the two sides, with \(S_p=\sum_{k=0}^{p-1}(A_d k+B_d)t_k\).
\begin{center}
\small
\renewcommand{\arraystretch}{1.00}
\begin{tabular*}{.88\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
 \(d\)& \(p\) & \(p^3\) & \(w\bmod p^3\) &
 \(S_p\) & \(B_dp\leg{-D_d}\)\\
\midrule
 \(16\) & \(5\) & \(125\) & \(31\) & \(100\) & \(100\)\\
 \(16\) & \(7\) & \(343\) & \(83\) & \(35\) & \(35\)\\
\midrule
 \(19\) & \(5\) & \(125\) & \(9\) & \(0\) & \(0\)\\
 \(19\) & \(19\) & \(6859\) & \(1006\) & \(6384\) & \(6384\)\\
\midrule
 \(27\) & \(7\) & \(343\) & \(96\) & \(126\) & \(126\)\\
 \(27\) & \(11\) & \(1331\) & \(1299\) & \(341\) & \(341\)\\
 \(27\) & \(23\) & \(12167\) & \(7391\) & \(713\) & \(713\)\\
\midrule
 \(43\) & \(7\) & \(343\) & \(230\) & \(217\) & \(217\)\\
 \(43\) & \(11\) & \(1331\) & \(739\) & \(1100\) & \(1100\)\\
 \(43\) & \(43\) & \(79507\) & \(78072\) & \(68198\) & \(68198\)\\
\midrule
 \(67\) & \(7\) & \(343\) & \(181\) & \(105\) & \(105\)\\
 \(67\) & \(17\) & \(4913\) & \(1961\) & \(3859\) & \(3859\)\\
 \(67\) & \(31\) & \(29791\) & \(26160\) & \(12214\) & \(12214\)\\
 \(67\) & \(67\) & \(300763\) & \(50829\) & \(220430\) & \(220430\)\\
\midrule
 \(163\) & \(7\) & \(343\) & \(230\) & \(105\) & \(105\)\\
 \(163\) & \(11\) & \(1331\) & \(1057\) & \(924\) & \(924\)\\
 \(163\) & \(19\) & \(6859\) & \(1158\) & \(4579\) & \(4579\)\\
 \(163\) & \(41\) & \(68921\) & \(5941\) & \(21484\) & \(21484\)\\
 \(163\) & \(127\) & \(2048383\) & \(279560\) & \(677926\) & \(677926\)\\
 \(163\) & \(163\) & \(4330747\) & \(2241418\) & \(1942797\) & \(1942797\)\\
\bottomrule
\end{tabular*}
\end{center}
This completes the proof of \eqref{eq:d16}--\eqref{eq:d163}.\hfill\(\square\)

\subsection*{Longer truncations}
For a fixed \(d\), write \(S_0=0\) and
\(S_n=\sum_{k=0}^{n-1}(A_dk+B_d)g_kw^k\) for \(n\ge1\).
Using the exact identity \eqref{eq:row}, we recover the following case
of \cite[Theorem~28.1]{PMM} without the transfer and crystalline
comparison hypotheses.

\begin{corollary}
Suppose that \(p>3\), \(p\nmid j_d d m\) and \(R(w)\in\Z_p^\times\),
as in Section~\ref{sec:lift}. For every integer \(n\ge1\),
\begin{equation}
 S_{pn}-p\leg{-D_d}S_n\in p^3 n^3 g_n\Z_p. \label{eq:block}
\end{equation}
\end{corollary}

\begin{proof}
At \(P\) we have \(f=g=w\) and \(\lambda=w^{p-1}\). With
\(\eta=\chi\varepsilon=\leg{-D_d}\), define
\[
 Z(X)=B_d C_0(X)+A_d C_1(X)-p\eta(B_d+A_dX).
\]
Here \(C_i\) denotes the series of Section~\ref{sec:reduction} with
its coefficients evaluated at \(P\). The first two rows of \(F_w\)
are \(\LL_w(C_0)\) and \(\LL_w(C_1)\).
Thus \eqref{eq:row} gives \(\LL_w(Z)=0\) exactly. By
Section~\ref{sec:norm}, \(Z\) has degree at most two modulo \(p^3\).
On polynomials of degree at most two, \(\LL_w\) returns the coefficient
row. Hence \(Z\in p^3\Z_p\res{X}\).

For \(\Psi\in\Z_p\res{X}\) define
\[
 (\mathcal D_w\Psi)(X)=X^3\Psi(X)-NwH(X)\Psi(X+1).
\]
We recall the division argument of \cite[Proposition~4.1]{PM}.
The leading term of \(\mathcal D_w(X^j)\) is \(R(w)X^{j+3}\).
Since \(R(w)\) is a unit, successive cancellation of leading terms
writes each polynomial uniquely as \(\mathcal D_w\Psi+\rho\), where
\(\deg\rho<3\). The quotient and remainder maps preserve divisibility
by every power of \(p\), so both extend by continuity to restricted
series. Apply this decomposition to \(Z/p^3\). By \eqref{eq:kernel},
\(\LL_w\) annihilates the image of \(\mathcal D_w\), so
\(\LL_w(\rho)=0\) and hence \(\rho=0\). We obtain
\(Z=p^3\mathcal D_w\Psi\) with \(\Psi\in\Z_p\res{X}\).

For \(r\ge0\), the identities
\(\Phi(r)A_j(pr)=g_{pr+j}/g_r\) and \(w^r\lambda^r=w^{pr}\) give
\[
 g_rw^r Z(r)=S_{p(r+1)}-S_{pr}-p\eta(S_{r+1}-S_r).
\]
On the other hand, \((r+1)^3g_{r+1}=NH(r)g_r\) gives
\[
 g_rw^r Z(r)=p^3\bigl(r^3g_rw^r\Psi(r)
       -(r+1)^3g_{r+1}w^{r+1}\Psi(r+1)\bigr).
\]
Summing from \(r=0\) to \(n-1\) yields
\(S_{pn}-p\eta S_n=-p^3 n^3g_nw^n\Psi(n)\), proving \eqref{eq:block}.
\end{proof}

For the exceptional primes listed above, the finite verification
establishes only the case \(n=1\).

\section{Four rational transformations}\label{sec:levels}
We give a polynomial proof of the first three congruences, independent
of the CM tables. Degrees five and seven suffice for this purpose.
Degrees two and four will also explain the choice of isogeny for
\eqref{eq:d16}. Write \(\dot f=u\,df/du\) and work at \(u=\infty\).

\subsection*{The common parametrization}
Use the following functions \(G,A,B,C\) of \(u\), with the row indexed
by the degree \(m\). Here \(A,B\) without arguments denote polynomials.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}rrcccc@{}}
\toprule
 \(m\)& \(\omega\)& \(G\)& \(A\)& \(B\)& \(C\)\\
\midrule
 \(2\)& \(4096\)& \(1\)& \(u+64\)& \(u+256\)& \(u+16\)\\
 \(4\)& \(256\)& \(u+16\)& \((u+16)^2\)& \(u^2+256u+4096\)& \(u^2+16u+16\)\\
 \(5\)& \(125\)& \(1\)& \(u^2+22u+125\)& \(u^2+250u+3125\)& \(u^2+10u+5\)\\
 \(7\)& \(49\)& \(1/A\)& \(u^2+13u+49\)& \(u^2+245u+2401\)& \(u^2+5u+1\)\\
\bottomrule
\end{tabular*}
\end{center}
With \(u=\omega/t_m\) in Maier's parametrization
\cite[Tables~4 and 5]{Maier}, the reciprocal \(j\)-invariants are
\begin{equation}
 X=\frac{u^mG}{B^3}\sim u^{-1},\qquad
 Y=\frac{uG}{C^3}=X(\omega/u)\sim u^{-m}.
 \label{eq:XY}
\end{equation}
Write \(l_Z=\dot Z/Z\). With \(\eta=\dot G/G\), set
\[
 H_X=(m+\eta)B-3\dot B,\qquad H_Y=(1+\eta)C-3\dot C.
\]
Then \(l_X=H_X/B\) and \(l_Y=H_Y/C\). Clearing denominators and
expanding gives
\begin{equation}
 A H_X^2=B^3-1728u^mG,\qquad
 A H_Y^2=m^2(C^3-1728uG).
 \label{eq:factor}
\end{equation}

For \(m=5,7\) these identities also recover the coefficients.
Start with \(A=u^2+\alpha u+\omega\) and \(C=u^2+\beta u+c_0\), where
\(c_0=5,1\), respectively. The involution gives
\(B=(u^2/c_0)C(\omega/u)\). In the second identity of \eqref{eq:factor},
multiply through by \(A\) for \(m=7\), and compare coefficients as follows.
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.78\linewidth}{@{\extracolsep{\fill}}rccc@{}}
\toprule
 \(m\)& Coefficient of \(u\)& Coefficient of \(u^m\)& \((\alpha,\beta)\)\\
\midrule
 \(5\)& \(175\beta-\alpha=1728\)& \(5\alpha=11\beta\)& \((22,10)\)\\
 \(7\)& \(\alpha+343\beta=1728\)& \(5\alpha=13\beta\)& \((13,5)\)\\
\bottomrule
\end{tabular*}
\end{center}

\subsection*{A single formula for the weight}
Take \(x_1=X\), \(x_2=Y\) in \eqref{eq:defM}. By \eqref{eq:factor},
\[
 \frac{l_X^2}{R(X)}=\frac BA,\qquad
 \frac{l_Y^2}{R(Y)}=\frac{m^2C}{A},\qquad
 K^2=\frac{R(X)B}{m^2R(Y)C}.
\]
Put \(\Lambda=\dot C/C-\dot B/B\). Logarithmic differentiation of \(K^2\)
using \(\dot R(Z)/R(Z)=-2l_Za(Z)\) gives \(4l_Yh=\Lambda\).
The common factor \(G\) cancels from \(X/Y\), giving
\(l_X-l_Y=m-1+3\Lambda\). Consequently
\begin{equation}
 K-1=\frac{m-1+3\Lambda}{l_Y},\qquad
 \frac{2h}{K-1}=\frac{\Lambda}{2(m-1+3\Lambda)}.
 \label{eq:lambda}
\end{equation}
Thus a single logarithmic derivative gives the coefficient ratio
\(B_d/A_d\) at the required point.

\subsection*{Three specializations at levels five and seven}
For \(d=16,19,27\) take \(m=5,5,7\), respectively. Clearing the
denominators in \(X=Y=1/j_d\) gives the monic greatest common divisor
\[
 q_d(u)=\gcd_{\Q[u]}\bigl(B^3/G-j_du^m,\ C^3/G-j_du\bigr).
\]
The Euclidean algorithm gives the following quadratics. Choose the
indicated root \(u_0\) in each row, so \(u_0\bar u_0=\omega\).
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrcccc@{}}
\toprule
 \(d\)& \(m\)& \(q_d(u)\)& \(u_0\)& \(A(u_0)\)& \(C(u_0)\)\\
\midrule
 \(16\)& \(5\)& \(u^2+4u+125\)& \(-2-11\ii\)& \(18u_0\)& \(6(u_0-20)\)\\
 \(19\)& \(5\)& \(u^2-14u+125\)& \(7-2\sqrt{-19}\)& \(36u_0\)& \(24(u_0-5)\)\\
 \(27\)& \(7\)& \(u^2-11u+49\)& \((11-5\sqrt{-3})/2\)& \(24u_0\)& \(16(u_0-3)\)\\
\bottomrule
\end{tabular*}
\end{center}
In the respective rows one checks
\[
 (u_0-20)^3=1331u_0,\qquad (u_0-5)^3=-64u_0,\qquad (u_0-3)^3=-125.
\]
Thus \(C(u_0)^3=j_du_0G(u_0)\), so \(X(u_0)=Y(\bar u_0)=Y(u_0)=1/j_d\).
Differentiating first and reducing modulo \(q_d\) afterwards gives
\[
 \left.\frac{(B\dot C-C\dot B,\,BC)}{u^2}\right|_{u=u_0}=
 \begin{cases}
  (5280,4356) & (d=16),\\
  (9600,9216) & (d=19),\\
  (7440,6400) & (d=27).
 \end{cases}
\]
Using \(\Lambda=(B\dot C-C\dot B)/(BC)\) and \eqref{eq:lambda} gives
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}rcccc@{}}
\toprule
 \(d\)& \(\Lambda(u_0)\)& \(l_Y(u_0)\)& \(K(u_0)\)& \(2h(u_0)/(K(u_0)-1)\)\\
\midrule
 \(16\)& \(40/33\)& \(-21(2-\ii)/11\)& \((-3-4\ii)/5\)& \(5/63\)\\
 \(19\)& \(25/24\)& \(-3(19-\sqrt{-19})/16\)&
 \((-9-\sqrt{-19})/10\)& \(25/342\)\\
 \(27\)& \(93/80\)& \(-253(9-\sqrt{-3})/480\)&
 \((-13-3\sqrt{-3})/14\)& \(31/506\)\\
\bottomrule
\end{tabular*}
\end{center}
Thus \(K(u_0)=\kappa\) in every row. Conjugation inverts \(\kappa\)
and fixes the weight.

\subsection*{A polynomial proof of the differential identity}
For each of the four levels and \(Z=X,Y\), put
\[
 \rho_Z=\frac{\dot l_Z}{l_Z}+l_Za(Z)
   =\frac12\,\frac{d}{d\log u}\log\frac{l_Z^2}{R(Z)},\qquad
 I_Z=l_Z^2 b(Z)-\frac{\dot\rho_Z}{2}+\frac{\rho_Z^2}{4}.
\]
Differentiating \(2l_Yh=\rho_Y-\rho_X\) shows that \(I_X=I_Y\)
is equivalent to \(\dot h=l_Y(b(Y)+a(Y)h-h^2)-l_XK b(X)\).
Take \((T,e,k)=(B,m,1)\) or \((C,1,m)\) and write
\[
 Z=\frac{u^eG}{T^3},\qquad W=AT,\qquad L=A\dot T-T\dot A,\qquad
 \rho_Z=\frac L{2W}.
\]
Since \(l_Z^2/R(Z)=k^2T/A\), direct expansion gives
\[
 16W^2I_Z=960k^2u^e AG-4(W\dot L-L\dot W)+L^2=16P_m(u)T^2,
\]
where \(P_2=12u\), \(P_4=4u(u+16)^2\), \(P_5=3u(u^2+23u+125)\) and
\(P_7=2u(u^2+16u+49)\). Hence \(I_X=I_Y=P_m/A^2\), which together
with the definition of \(h\) proves \eqref{eq:pullback}.

\subsection*{Specialization on the projective line}
For the three points above, the proof of Section~\ref{sec:lift} works
on \(\mathbf P^1_{\Z_p}\) with \(t=X\), the cusp \(u=\infty\), and
\(P\) given by \(u=u_0\). Suppose \(p>3\), \(p\nmid mj_d\) and \(R(w)\)
is a unit. The norm of \(u_0\) is \(\omega\), so \(u_0,A(u_0),G(u_0)\)
are units. Equations \eqref{eq:XY} and \eqref{eq:factor} then show
successively that \(B,C,H_X,H_Y\) are units at \(u_0\). Thus both maps
are \'etale there. At infinity \(X\) is a parameter and \(Y/X^m\) has
constant term one. This verifies the local conditions for \eqref{eq:compat}.
The three specializations above now give \eqref{eq:d16}--\eqref{eq:d27}
by Sections~\ref{sec:criterion} and~\ref{sec:finish}, without using
tabulated CM values.

\subsection*{The underlying power series}
For all four transformations let \(\mathcal F(x)=\sum_{n\ge0}g_n x^n\).
By Section~\ref{sec:norm} and \(\theta\log\sqrt{R(x)}=-a(x)\) we have
\[
 V(x)=\sqrt{R(x)}\,E(x)\jet\mathcal F(x),\qquad
 \theta V=B(x)V,\qquad V(0)=(1,0,0)^{\trp}.
\]
Choose square roots with constant term one. By \eqref{eq:pullback},
\(V(Y)\) and \(MV(X)/m\) satisfy the same equation at \(t=X=0\).
Since \(M(0)=\diag(m,1,1/m)\), uniqueness gives equality.
The first component yields
\[
 \frac{\mathcal F(Y)}{\mathcal F(X)}
 =\frac{1}{mK}\sqrt{\frac{R(X)}{R(Y)}}=\sqrt{\frac CB}.
\]
Define \(\mathcal T(x)=\log x+O(x)\) by
\(\theta\mathcal T=1/(\sqrt R\,\mathcal F)\). The last formula gives
\(\dot{\mathcal T}(Y)=m\dot{\mathcal T}(X)\), where dots indicate
differentiation after substitution. Since \(Y/X^m\to1\), the constant
of integration is zero, so \(\mathcal T(Y)=m\mathcal T(X)\).
These are formal identities at the cusp.

\section{A second proof via the quartic transformation}\label{sec:quartic}
\sectionmark{The quartic transformation}
To prove \eqref{eq:d16} using the generator \(2\ii\), compose two
quadratic transformations. Put
\[
 x(T)=\frac{T^2}{(T+256)^3},\qquad y(T)=\frac{T}{(T+16)^3},\qquad
 T=\frac{u^2}{u+16},\quad S=u(u+16).
\]
Then \(y(T)=x(S)\), and \(X=x(T),Y=y(S)\) are the functions in
\eqref{eq:XY} for \(m=4\). The squares of the two multipliers satisfy
\[
 \frac{T+16}{T+256}\,\frac{S+16}{S+256}
   =\frac{u^2+16u+16}{u^2+256u+4096}=\frac CB.
\]
At \(u_0=16\), the fixed point of \(u\mapsto256/u\), we find
\[
 X=Y=w=66^{-3},\quad l_Y=-\frac{63}{22},\quad
 \Lambda=\frac{10}{11},\quad K=-1,\quad \frac{2h}{K-1}=\frac5{63}.
\]
Thus \eqref{eq:lambda} gives the same weight as at level five.
Here \(T=8,\ S=512\), and the intermediate value
\(y(8)=x(512)=1/1728\) is a zero of \(R\).
We therefore apply \eqref{eq:compat} directly to the composite.
For \(p>3\) with \(p\nmid66\) and \(p\ne7\), the local conditions
hold since \(A=1024,\ B=8448,\ C=528\), \(R(w)=1323/1331\) and
\(l_X=-l_Y=63/22\). Section~\ref{sec:finish} covers \(p=7\).

Now \(M(P)\) is rational and \(\kappa=-1\). Put \(c=5/126\) and
\(J=S(c)LS(c)^{-1}\) as in Section~\ref{sec:criterion}.
The commutation relation \(M(P)L=LM(P)\) says that \(J\) commutes
with \(\diag(-1,1,-1)\). It preserves the middle axis and the plane
spanned by the standard basis vectors \(e_0,e_2\). On this plane
\(Q(v)=v_0v_2\), so \eqref{eq:form} forces \(J\) either to preserve
the two coordinate lines or to interchange them.

\newpage
\subsection*{Determining the sign for a repeated eigenvalue}
Write \(\varepsilon=1\) if the lines are preserved and \(-1\) if they
are interchanged. The two multipliers have product \(p^2\) by
\eqref{eq:form}, so \(\det J=p^3\) gives \(J_{11}=\varepsilon p\).
Let \(V=S(c)E(w)\). Since \(p\nmid126\) and \(R(w)\) is a unit,
\(V\) is lower triangular over \(\Z_p\) with diagonal \(1,1/2,1/2\).
Thus \(V^{-1}\) is integral and \(J=\chi V F_w V^{-1}\).
By Section~\ref{sec:norm}, the last two columns of \(F_w\) are
divisible by \(p,p^2\), respectively. As \(V^{-1}e_2=2e_2\) and
the first row of \(V\) is \((1,0,0)\), we obtain
\[
 Je_2\in p^2\Z_p^3,\qquad J_{00}\equiv\chi H_p(w)\pmod p.
\]
Let \(a,b\) be the nonzero entries of \(Je_0,Je_2\), respectively.
Then \(a\in\Z_p\), \(b\in p^2\Z_p\), and \(ab=p^2\), so \(a\) is a
unit. If the two lines are preserved, \(J_{00}=a\), whereas if they
are interchanged, \(J_{00}=0\). Hence \(\varepsilon=1\) exactly when
\(H_p(w)\not\equiv0\pmod p\).

The factorial blocks in Section~\ref{sec:reduction} give
\(g_{pn+j}\equiv g_n g_j\pmod p\) for \(j<p\). Hence
\(\mathcal F(x)\equiv H_p(x)\mathcal F(x^p)\pmod p\).
Apply this to the quadratic transformation and cancel the formal unit
\(\mathcal F(x(T)^p)\). Frobenius gives the rational identity
\[
 H_p(y(T))\equiv\left(\frac{T+16}{T+256}\right)^{(1-p)/2}
 H_p(x(T))\pmod p.
\]
At \(T=512\), the ratio \(11/16\) is a unit. Thus \(H_p(w)\) vanishes
modulo \(p\) exactly when \(H_p(1/1728)\) does. For \(n=\lfloor p/6\rfloor\)
the Legendre polynomial \(\mathcal P_n\) satisfies
\[
 H_p(s/1728)\equiv \mathcal P_n(\sqrt{1-s})^2\pmod p.
\]
Indeed, for \(v=\mathcal P_n(\sqrt{1-s})\) and \(\theta_s=s\,d/ds\),
Legendre's equation gives
\[
 (1-s)\theta_s^2 v=(s/2)\theta_s v-sn(n+1)v/4.
\]
Write \(\theta_s^2v=\alpha\theta_sv+\beta v\), where
\(\alpha=s/(2(1-s))\) and \(\beta=-sn(n+1)/(4(1-s))\).
For \(z=v^2\), differentiation gives
\[
 \theta_s^3z=3\alpha\theta_s^2z+
 (\theta_s\alpha-2\alpha^2+4\beta)\theta_sz+
 (2\theta_s\beta-4\alpha\beta)z.
\]
Since \(-n(n+1)\equiv5/36\pmod p\), substitution gives
\(\theta_s^3z\equiv sH(\theta_s)z\pmod p\).
The parity relation \(\mathcal P_n(-x)=(-1)^n\mathcal P_n(x)\)
shows that \(z\) is a polynomial in \(s\) of degree at most \(n\),
with \(z(0)=1\). The recurrence of Section~\ref{sec:reduction}
determines each coefficient of \(s^j\) for \(1\le j<p\) uniquely
because \(j^3\) is a unit. Since \(n<p\), these coefficients and the constant term determine
both \(z\) and \(H_p(s/1728)\) modulo \(p\), proving the claim.
Now \(\mathcal P_n(0)=0\) for odd \(n\), while
\(\mathcal P_{2j}(0)=(-1)^j\binom{2j}{j}/4^j\) is a unit for \(2j=n\).
Thus \(\varepsilon=1\) exactly when \(n\) is even, or \(p\equiv1\pmod4\).
This gives \(\chi\varepsilon=\leg{-33}\), and the middle row argument
of Section~\ref{sec:criterion} proves \eqref{eq:d16} again.\hfill\(\square\)

\clearpage
\phantomsection
\pdfbookmark[1]{References}{references}

\par\bigskip\medskip
\begin{samepage}
\par Zhi-Hong Sun
 \par School of Mathematics
and Statistics
\par Huaiyin Normal University
\par Huaian, Jiangsu 223300, P.R. China
\par Email:
zhsun@hytc.edu.cn
\par Homepage:
https://maths.hytc.edu.cn/szh.htm
\end{samepage}

\begin{thebibliography}{99}
\markboth{References}{}
\small
\setlength{\itemsep}{2pt}
\bibitem{CG}
H. Cohen and J. Guillera,
\href{https://arxiv.org/abs/2101.12592}
{Rational hypergeometric Ramanujan identities for \(1/\pi^c\): survey and generalizations},
arXiv:2101.12592 (2021).

\bibitem{Maier}
R. S. Maier,
\href{https://arxiv.org/pdf/math/0611041\#page=12}
{On rationally parametrized modular equations},
\emph{J. Ramanujan Math. Soc.} \textbf{24} (2009), 1--73.

\bibitem{Milla}
L. Milla,
\href{https://arxiv.org/pdf/1809.00533v6\#page=43}
{A detailed proof of the Chudnovsky formula with means of basic complex analysis},
arXiv:1809.00533v6 (2021), Tables 10.1 and 10.2.

\bibitem{Parson}
J. Parson,
\href{https://math.stanford.edu/~conrad/vigregroup/vigre03/moduli.pdf}
{Moduli of elliptic curves}, Stanford VIGRE seminar notes,
Sections 7.2 and 7.3.

\bibitem{PM}
S. Pineda Montoya,
\href{https://hexagonmath.org/2612.00906v1}
{Stationary digit transfer for factorial ratios and supercongruences at double Hasse roots},
preprint, Hexagon 2612.00906v1, 9 December 2026.

\bibitem{PMM}
S. Pineda Montoya and V. Men\dj u\v{s}i\'c,
\href{https://hexagonmath.org/pdf/2612.08173v1\#page=229}
{Supercongruences for Ap\'ery-like sequences and truncated periods},
preprint, Hexagon 2612.08173v1, 25 December 2026.

\bibitem{ZHD}
Z.-H. Sun,
\href{https://arxiv.org/pdf/1302.1715v8\#page=16}
{Congruences for Domb and Almkvist--Zudilin numbers},
\emph{Integral Transforms Spec. Funct.} \textbf{26} (2015), 642--659.

\bibitem{ZHS}
Z.-H. Sun,
\href{https://arxiv.org/pdf/2611.16834v2\#page=37}
{Congruences involving the products of three binomial coefficients II},
arXiv:2611.16834v2 (2026).

\bibitem{ZWS}
Z.-W. Sun,
\href{https://arxiv.org/pdf/0911.5665v59\#page=9}
{Open conjectures on congruences},
arXiv:0911.5665v59 (2011), pp.~9--11.

\bibitem{Zud}
W. Zudilin,
\href{https://arxiv.org/pdf/0805.2788\#page=7}
{Ramanujan-type supercongruences},
\emph{J. Number Theory} \textbf{129} (2009), 1848--1857.
\end{thebibliography}
\end{document}